\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{enumitem,booktabs,microtype,needspace,array,tabularx,graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,fit,decorations.pathreplacing}
\usepackage{xurl}
\usepackage[colorlinks=true,allcolors=MidnightBlue,bookmarksnumbered=true,pdfstartview=FitH]{hyperref}
\usepackage{bookmark}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Smooth integral cubics with prescribed local fibres and unstable motivic suspensions}}
\microtypesetup{expansion=false}
\setlist{itemsep=2pt,topsep=4pt,leftmargin=2.1em}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{question}{Question}

\theoremstyle{remark}

\definecolor{ink}{HTML}{145574}
\newcommand{\A}{\mathbb A}\newcommand{\Z}{\mathbb Z}\newcommand{\C}{\mathbb C}
\newcommand{\G}{\mathbb G_m}\newcommand{\Q}{\mathbb Q}\newcommand{\F}{\mathbb F}

\newcommand{\R}{\mathbb R}\DeclareMathOperator{\Th}{Th}\DeclareMathOperator{\Tot}{Tot}
\title[Local fibres and cubic suspensions]{Smooth integral cubics with prescribed local fibres and unstable motivic suspensions}
\author{Eren Ercan}
\email{eren321@gmail.com}
\begin{document}
\begin{abstract}
At finitely many primes prescribe arbitrary nonempty smooth affine
hypersurfaces of degree at most three. At the real place prescribe
a finite based complex. One smooth integral cubic realizes all the
finite inputs up to affine factors, including their compatible
infinitesimal lifts, and any sufficiently high suspension of the
complex as its entire real homotopy type. It satisfies strong
approximation away from infinity. At every other prime no affine
stabilization of the geometric fibre is affine space. We also realize
the unstable motivic suspension $S^{2c-1,c}\wedge X_+$ of any smooth
separated finite-type scheme over a field by one affine cubic for
all sufficiently large $c$, with a relative version over regular
affine bases.
\end{abstract}
\maketitle
\tableofcontents

\section{Independent real and finite fibres}
How much of a cubic can be prescribed place by place? At infinity
we specify its entire homotopy type up to suspension. At a finite
prime we specify a smooth hypersurface up to a product with affine
space. The same equation also controls all higher congruences.
\begin{theorem}\label{thm:places}
Let $S$ be a finite set of primes and let $K$ be a nonempty finite
based CW complex. For each $p\in S$ prescribe a nonempty smooth affine
hypersurface $X_p=V(q_p)\subset\A^{n_p}_{\F_p}$ of degree at most three.
For every sufficiently large integer $m$ there exists a smooth cubic
hypersurface $Y\subset\A^{D+1}_{\Z}$ such that
\[
 Y(\R)\simeq\Sigma^mK,\qquad
 Y_{\F_p}\cong X_p\times\A^{D+1-n_p}_{\F_p}\quad(p\in S).
\]
After choosing the point in the real locus, the first equivalence is
pointed. For each $p\in S$, and each smooth affine lift
$\mathcal X_p/\Z_p$ of $X_p$, the displayed isomorphism extends to
compatible isomorphisms over $\Z/p^j$ for every $j\ge1$.

All geometric fibres outside $S$, including the generic fibre, are
rational and factorial. At each finite $p\notin S$ no product of the
geometric fibre with any affine space is isomorphic to affine space.
If every $X_p$ is geometrically integral, the coordinate ring of
$Y$ is factorial. If a point of $X_p(\F_p)$ is specified at each
chosen prime, $Y$ has an integral point projecting to each of them.
\end{theorem}

\begin{figure}[htbp]
\centering
{\renewcommand{\arraystretch}{1.22}\begin{tabular}{@{}lll@{}}\toprule Place & Prescribed data & Conclusion for $Y$\\\midrule
$\infty$ & a finite based complex $K$ & $Y(\mathbb R)\simeq\Sigma^m K$\\
$p\in S$ & a smooth cubic-or-lower fibre $X_p$ & $X_p\times\mathbb A^{D+1-n_p}$ modulo $p$\\
$p\notin S$ & outside the prescribed list & no stable affine-space fibre\\\bottomrule\end{tabular}}
\caption{At the selected primes the comparison with a smooth affine lift extends compatibly through all powers of $p$. The last row records the obstruction after arbitrary affine-space stabilization over the geometric residue field.}\label{fig:fibres}
\end{figure}

The number of variables can grow with the inputs and with $m$.
If the input cubic terms are disjoint squarefree triples, the total
cubic terms may also be taken disjoint and squarefree. Their coefficients
are integral and can depend on the local data. The theorem applies to
arbitrary coefficients and arbitrary intersections between cubic terms
in the input equations.

\begin{center}\small
\begin{tabularx}{\linewidth}{@{}lX@{}}\toprule
Choice of input & Consequence\\\midrule
One linear equation at each $p\in S$ & The formal completions at precisely the specified primes are formal affine spaces.\\
A smooth affine Weierstrass curve at $p$ & The special fibre retains the entire affine elliptic curve as a factor. The generic fibre is rational and factorial.\\
Motivic cubic models in each residue field & The unstable motivic types of the specified local cubic models survive under the affine-space products.\\\bottomrule
\end{tabularx}
\end{center}

\section{Cubic models of suspensions}
Before interpolating the equations, we give the two constructions
used to produce the real and motivic inputs.
\begin{center}\small
\begin{tabularx}{\linewidth}{@{}lX@{}}\toprule
Input & Pointed homotopy type of the cubic\\\midrule
Finite based CW complex $(K,k)$ & $Y(\R)\simeq\Sigma^m(K,k)$, with the entire homotopy type prescribed (Theorem~\ref{thm:real}).\\
Smooth $X$ over a regular base & $(Y,y)\simeq S^{2c-1,c}\wedge X_+$ in unstable motivic homotopy (Theorem~\ref{thm:mot}).\\
\bottomrule\end{tabularx}\end{center}
Over $\R$ the first assertion realizes, for instance, the suspension of a Moore
space with prescribed finite cyclic homology. The radius of connectivity can
grow without bound while this torsion remains. More generally every finite CW
spectrum becomes the reduced suspension spectrum of the real locus of one such
cubic after a shift: any finite collection of stable cell attachments can be
represented by maps of spaces after a common finite suspension.

\section{Real points with a prescribed suspension}
All spaces in this section are pointed at a chosen point when they occur in a
smash product or a reduced suspension. Smoothness over $\Z$ below includes
smoothness of the geometric fibre in each residue characteristic.
\begin{theorem}\label{thm:real}
For every nonempty finite based CW complex $(K,k)$, there is $m_0$ such that
for each $m\ge m_0$ a smooth affine cubic hypersurface $Y/\Z$ with an integral section $y\in Y(\Z)$
satisfy
\[
                  (Y(\R),y)\simeq\Sigma^m(K,k).
\]
Given any $N\ge2$, one can further require compatible scheme isomorphisms
$Y_{\Z/N^j}\simeq\A^D_{\Z/N^j}$ for all $j\ge1$, where $D$ is the relative
dimension. Every geometric fibre is rational and factorial. Its cubic
monomials have coefficient one and disjoint sets of three distinct variables.
Degree three is the least uniform hypersurface degree for this assertion.
\end{theorem}

\begin{lemma}\label{lem:susp}
Let $f:\R^a\to\R$ be smooth, let $F=f^{-1}(0)$, and assume that $0$ is a
regular value and $x_0\in F$. Then
\[
 (\{(x,u,v):f(x)+uv=0\},(x_0,0,0))\simeq \Sigma(F,x_0).
\]
\end{lemma}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,every node/.style={font=\small}]

\node (a) at (0,0) {$\{0,1\}$};\node (b) at (3.1,0) {$S^1$};\node (c) at (6.2,0) {$S^2$};
\draw[->] (a)--node[above] {adjoin $uv$}(b);\draw[->] (b)--node[above] {adjoin $u'v'$}(c);
\end{tikzpicture}
\caption{Start with $f(x)=x(x-1)$ and basepoint zero. Its zero fibre has two points. The regular-value lemma identifies the real zero fibre after adjoining each new split pair with the next reduced suspension. Regularity persists because a critical zero would require both new coordinates to vanish and the old zero to be critical.}\label{fig:susp}
\end{figure}

\begin{proof}
Let $H$ be the displayed smooth hypersurface and $p:H\to\R$ its
$u$-coordinate, with section $s(u)=(x_0,u,0)$. Off $u=0$ the space $H$ is
$\R^a\times\R^*$; hence $s:\R^*\to H^*=p^{-1}(\R^*)$ is a homotopy
equivalence. The central submanifold $D=F\times\R_v$ has normal line
trivialized by $du$. Indeed $dp$ is onto along $D$, as $df$ is nonzero on $F$.
Consider the square of inclusions
\[
\begin{array}{ccc}
\R^*&\longrightarrow&\R\\
\downarrow s&&\downarrow s\\
H^*&\longrightarrow&H .
\end{array}
\]
Take homotopy cofibers, adjoining disjoint base points first. Taking vertical
cofibers first, the total cofiber is the cofiber of $s:\R_+\to H_+$,
which is homotopy equivalent to $(H,s(0))$ because $\R$ is contractible.
Taking horizontal cofibers first and using tubular neighbourhoods identifies
the total cofiber with that of
$S^1\to S^1\wedge D_+$. The section meets $D$ transversely at
$(x_0,0)$ and induces the identity on its trivialized normal line.
The latter map is thus the smash of $S^1$ with inclusion of this point.
Its cofiber is $S^1\wedge (F,x_0)$.
\end{proof}

\begin{lemma}\label{lem:rational-ck}
If a compact smooth manifold with boundary $M^D$ embeds properly and
smoothly in $D^{D+1}$, its interior is diffeomorphic to a regular real
zero fibre of a polynomial with integer coefficients on $\R^{D+1}$.
\end{lemma}
\begin{proof}
The zero-dimensional case follows by prescribing distinct integer roots. For a compact manifold with empty boundary take the constant end polynomial $P=1$ and apply the compact approximation argument below. For a nonempty end, we make the coefficient choices in Calcut--King \cite[Lemmas 2 and 3]{CK}
explicit. In their Lemma 2, Assertion 1, the compact boundary model at
infinity is constructed from a finite transverse arrangement of compact
hypersurfaces $p_\alpha=0$. Each $p_\alpha$ can be chosen with positive
definite highest homogeneous part by their perturbation
$p_\alpha+\epsilon\|z\|^{2k}$. Each marked forest crossing $x_e$ belongs
to exactly one member of this arrangement and is a smooth crossing.

Choose distinct rational points $x'_e$ close to the $x_e$.
First multiply each $p_\alpha$ by a sufficiently high power of
$1+\|z\|^2$ so that its degree exceeds the number of crossings.
Rational polynomials of the same degree approximate its coefficients
arbitrarily well. Enforce vanishing at its designated $x'_e$ by subtracting
its value at each of those points times a rational Lagrange polynomial
which is one there and zero at the other designated points. Products of
affine linear functions yield these interpolants, with coefficients
bounded as $x'_e\to x_e$ since the points are distinct.
The corrections have lower degree and tend to zero with the original
perturbations. The overt leading forms keep all real zeros in one ball.
Transversality and compact isotopy preserve the arrangement; in disjoint
small balls meeting a single hypersurface each forest edge can be adjusted
to cross at its marked $x'_e$. Thus the input of their Assertion 2 can be
taken with $p=\prod p_\alpha$ and $r=\prod_e\|z-x'_e\|^2$ rational.
All small positive constants in Assertion 3 are chosen by strict
inequalities, with $b=c\epsilon$, so may be taken rational.

Their end polynomial is $P(x,s)=g^*(x,1,s)$, where $g^*$ is the
homogenization of $g(z,t)=p(z)^2+bt^2-2ct r(z)$. Increase $\deg p$
further if necessary so that its leading form is positive definite and
$\deg p>\#\{e\}$. At $s=0$ the only real zero of $P$ is the origin.
For $t>0$ its zeros are obtained from $g=0$ by
$(x,s)=(z/t,1/t)$. On $g=0$, $p(z)^2\le2ct r(z)$ forces
$t\ge C\|z\|^2$ for large $\|z\|$. Thus points with $t\ge1$ have bounded
image under the indicated transformation. Consequently all zeros sufficiently
far out come from $0<t<1$, where Assertion 3 and its proof give
$\nabla_z g\ne0$. Hence $P$ itself defines the regular end over $\Q$.

At infinity the zeros of the semialgebraic function
$P^2+\|x\wedge\nabla P\|^2$ are radial critical points of this regular
end. The critical values of the squared radius are a semialgebraic subset of
measure zero, hence finite. This gives precisely the polynomial lower bound
at infinity used in Calcut--King Lemma 3. Take a smooth global defining
function for the proper hypersurface in that lemma. Outside a large ball
it differs from $P$ by a smooth nowhere-zero factor, since both are regular
there. The exterior is connected; choose the sign and interpolate by a
positive factor to obtain a defining function $f$ equal to $P$ there. Their proof uses only the regular end and a weighted
$C^1$ approximation of the compactly supported $v=f-P$; the isotopy
requires the error in the function and gradient to be at most
$\epsilon(1+\|x\|^2)^{-k}$. Such an approximation can have rational
coefficients. Transfer $(1+\|x\|^2)^{k+1}v(x)$ to the stereographic sphere,
extending by zero near the point at infinity. Approximate it in $C^1$ on
the sphere by a polynomial with rational coefficients (smooth polynomial
approximation followed by coefficient approximation). Pull back by rational
stereographic coordinates and divide by $(1+\|x\|^2)^{k+1}$. The derivative
of the stereographic map is bounded, so the required weighted error follows
by choosing the approximation sufficiently close. Adding $P$ and clearing
the positive denominator and coefficient denominators gives the integral
polynomial with the same regular real zero fibre.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:real}]
Model $K$ by a finite polyhedron in some $\R^d$ and take a compact smooth
regular neighbourhood $M$; its interior is homotopy equivalent to $K$
\cite[Ch.~7]{Wall}. Place $M$ in a coordinate chart of $S^d=\partial
D^{d+1}$. Push its interior into a collar by a small positive smooth
boundary-defining function on $M$. The resulting embedding of $M$ in the ball
takes its boundary to the sphere and meets the sphere transversely.
Lemma~\ref{lem:rational-ck} gives an integral polynomial $f$ with real
zero set diffeomorphic to $\operatorname{int} M$ and $df\ne0$ at every real zero.
For the prescribed $N$ replace $f$ by a multiple $Nf_0$, which preserves
these real properties. Choose $x_0$ corresponding to the base point.

Complex singular zeros of $f$ require a modification before applying the
cubic construction. Write $z=(z_1,\ldots,z_{d+1})$ and set
\[
 h=f^2+\sum_j(\partial_{z_j}f)^2,\qquad
 G(z,a,b)=f(z)+(h(z)a-1)b.
\]
The function $h$ is strictly positive on $\R^{d+1}$. Hence $a'=ha-1$ is
a global smooth change of real coordinates, and
$G^{-1}(0)(\R)\simeq\Sigma(K,k)$ by Lemma~\ref{lem:susp}. In every geometric fibre over $\operatorname{Spec}\Z$,
points with $h=0$ are smooth since $\partial_bG=-1$ there. On $h\ne0$,
use the algebraic coordinate $a'=ha-1$. A singular zero there would
give $a'=b=0$ and $f=df=0$, which forces $h=0$. At every geometric point a relative partial derivative is a unit, so the
relative hypersurface Jacobian criterion gives smoothness of $G^{-1}(0)$ over $\Z$.

To cubicize $G$, evaluate it using additions and $g$ multiplication gates,
including a redundant gate if needed. For each multiplication with affine
operands $L_i,M_i$ in the inputs and earlier outputs, take fresh coordinates
$a_i,b_i,d_i$ and record
\[
           a_i-L_i,\qquad b_i-M_i,\qquad a_ib_i-d_i .
\]
Call these errors $e_j$, for $1\le j\le 3g$, and call the final affine output
$P$. In error coordinates, a triangular polynomial change, $P(z,0)=G(z)$
where here $z$ includes the two added inputs. Write
$P(z,e)-G(z)=\sum_j e_jD_j(z,e)$. Translation of the multipliers by
the $D_j$ gives a polynomial equivalence
\[
 P+\sum_{j=1}^{3g}w_je_j+\sum_{i=1}^l s_it_i
 \quad\cong\quad
 G+\sum_{i=1}^{3g+l}u_iv_i .
\]
This is the circuit form of stable equivalence to a cubic
\cite[Cor.~3.2]{Stevens}. The disjoint fresh variables give precisely the
asserted highest terms. Put $b'=3g+l\ge2$. The right-hand zero fibre remains
smooth over $\Z$ by the same Jacobian criterion: a singular fibre point would
force all added coordinates to vanish and give a singular zero of $G$.
Every geometric fibre is rational by solving for $v_{b'}$ away from $u_{b'}=0$. In the coordinate
ring over every geometric residue field, $u_{b'}$ is a prime element: its quotient
is a polynomial extension of the hypersurface defined by
$G+\sum_{i<b'}u_iv_i$, irreducible by primitivity as a linear polynomial in
$v_1$. Inverting $u_{b'}$ gives a Laurent polynomial ring. Nagata's
factoriality criterion proves geometric factoriality. Repeated application
of Lemma~\ref{lem:susp} gives $m=1+3g+l$, so all sufficiently large $m$
occur. In the split coordinates, give the last pair the values $1,-G(0)$
and set the other variables to zero. The inverse integral polynomial change
carries this to a section. Its real point can be joined to the basepoint of
the suspension construction since every positive suspension of a nonempty
space is path connected.

Finally $h=N^2h_0$ for $h_0=f_0^2+\sum_j(\partial_j f_0)^2$.
In the split coordinates the equation over $\Z/N^j$ is
\[
   (1-N^2h_0a)b=Nf_0+\sum_i u_iv_i .
\]
The coefficient of $b$ is a polynomial unit over $\Z/N^j$, by the finite
geometric series. Projection omitting $b$ therefore gives an isomorphism
with affine space there. These projections use the same integral coordinates
for every $j$ and hence are compatible in $j$. Taking $N$ to be the product
of any prescribed finite set of primes also gives affine formal completion
at all of those primes.

Finally an affine real quadric with smooth zero fibre has empty real locus,
or is affine space up to affine factors, or has the homotopy type of a sphere.
Indeed one either eliminates a linear variable in the radical or diagonalizes
the quadratic part to $\|x\|^2-\|y\|^2=1$, reversing signs if necessary.
In particular its integral homology is torsion-free. Taking $K=\mathbb RP^2$
proves optimality.
\end{proof}

\section{A single cubic in unstable motivic homotopy}
Write $B=\operatorname{Spec} R$ for a regular noetherian affine base of
finite dimension. Let $T=\mathbb A^1/(\mathbb A^1\setminus0)$ and let
$S^{p,q}=(S^1_s)^{\wedge(p-q)}\wedge\G^{\wedge q}$ for $p\ge q$.
Here $S^1_s$ is the simplicial circle and $T\simeq S^{2,1}$. We work
throughout in the pointed unstable motivic homotopy category over $B$.
\begin{theorem}\label{thm:mot}
For every smooth separated finite-type $B$-scheme $X$, there is $c_0$ such
that for every $c\ge c_0$ there is a smooth affine cubic hypersurface $Y/B$
with a section $y$ and an equivalence
\[
                  (Y,y)\simeq S^{2c-1,c}\wedge X_+ .
\]
The geometric fibres are rational and factorial, and the cubic terms have
coefficient one and disjoint sets of three variables. Over every field every
positive-codimension ordinary Chow group of these cubic models vanishes.
\end{theorem}

\begin{proof}
By the Jouanolou--Thomason homotopy lemma \cite[Prop.~4.1.4(2)]{ADO},
$X$ admits a vector-bundle torsor with affine total space $A$. It is a
motivic equivalence, by local triviality. Embed $A$ in $\A^n_B$ and let
$N_A$ be its normal bundle. Its normal sequence splits on $A$, so
$T_{A/B}\oplus N_A\simeq\mathcal O_A^n$. Replace $A$ by $Z=\Tot(N_A)$.
The vector-bundle projection $\pi:Z\to A$ is another motivic equivalence.
The relative tangent sequence
\[
 0\to\pi^*N_A\to T_{Z/B}\to\pi^* T_{A/B}\to0
\]
splits on the affine $Z$. Thus $T_{Z/B}$ is free of rank $n$, including
when $X$ has components of different relative dimensions.

Present $Z$ by equations and evaluate them by a common circuit as above.
Embed its graph, with the three separate equations per gate and the affine
output equations, in $W=\A^M_B$. Include one independent zero coordinate
so that $U=W\setminus Z$ has a section $u$ at which this coordinate equals
one. The normal bundle $N$ of this graph has rank $a=M-n$ and
$N\oplus\mathcal O^n\simeq\mathcal O^M$. Both statements follow from
the split relative tangent sequence. Motivic purity \cite[\S3, Thm.~2.23]{MV}
gives the pointed equivalence
\[
         \Sigma_s(U,u)\simeq W/U\simeq\Th(N).
\]
For the first equivalence use the cofiber of $(U,u)\to(W,u)$ and the
pointed contraction of $W$ to $u$.

Add $r\ge n+1$ zero coordinates to the graph. Its new complement $U'$ in
$W\times\A^r$ is covered by $U\times\A^r$ and
$W\times(\A^r\setminus0)$. Their intersection is
$U\times(\A^r\setminus0)$. By Zariski descent and the contractions of
the affine factors, this cover exhibits $U'$ as the join of $U$ and
$\A^r\setminus0$. With the chosen section of $U$ and the first unit vector
of $\A^r\setminus0$, the pointed join is the suspension of the smash:
in the homotopy pushout of the two projections, collapse the contractible
union of the two cones on the pointed factors. Since
$(\A^r\setminus0,e_1)\simeq S^{2r-1,r}$, it follows that
\[
 (U',u')\simeq\G\wedge T^{\wedge(r-1)}\wedge\Th(N)
 \simeq \G\wedge T^{\wedge(a+r-1)}\wedge Z_+.
\]
The last equivalence uses an isomorphism
$N\oplus\mathcal O^{r-1}\simeq\mathcal O^{a+r-1}$. Put $c=a+r$;
the final right-hand side is $S^{2c-1,c}\wedge X_+$. Thus
$c_0=M+1$ suffices for this presentation.

If $g_1,\ldots,g_t$ are all the graph and zero-coordinate equations, set
$Y=\{\sum_j w_jg_j=1\}$. Over $D(g_j)$ solve for $w_j$, yielding a locally
trivial affine-space bundle $Y\to U'$ and a motivic equivalence.
Choose the section over a unit zero-coordinate direction by giving its
multiplier value one and all other multipliers value zero; the basepoint
in the join may be either cone vertex attached to its sections, joined
through the chosen section of the intersection. A redundant multiplication gives
degree precisely three when needed. On each geometric fibre the omitted
closed set has codimension $c\ge2$. The complement in affine space has
trivial Picard group, and a locally trivial affine-space bundle over a
regular scheme preserves the Picard group. This proves factoriality;
rationality follows from any trivializing open set. Over a field,
localization from affine space gives $\mathrm{CH}^i(U')=0$ for $i>0$;
affine-bundle homotopy invariance gives the same statement for $Y$.
\end{proof}

\paragraph{What the pointed equivalence transports.}
Mapping into any pointed motivic space $H$ now gives a bijection
$[(Y,y),H]\cong [X_+,\Omega^{2c-1,c} H]$ before stabilization, with
$\Omega^{p,q}$ denoting the corresponding iterated pointed mapping object.
Asok, Dubouloz and Østvær construct geometric models of pointed
$\mathbb P^1$-suspensions by deformation spaces \cite{ADO}. The equivalence
above specifies a single rational factorial cubic with disjoint top terms
for every sufficiently high suspension in the indicated bidegrees.
\begin{corollary}\label{cor:integral}
Let $K$ be a nonempty finite CW complex. For every sufficiently large $m$
there is a smooth affine cubic $Y/\Z$ with a section such that
$(Y(\R),y)\simeq\Sigma^mK_+$. Every geometric fibre is rational and
factorial. The positive-codimension ordinary Chow groups vanish both on
$Y/\Z$ and on every field fibre. Here $K_+$ carries a disjoint base
point. For a chosen $k\in K$ and $m\ge1$, its suspension splits as
$S^m\vee\Sigma^m(K,k)$.
\end{corollary}
\begin{proof}
Apply the noncompact rational algebraization theorem of Savi
\cite[Thm.~4.5]{Savi} to the nonsingular algebraic model of
$\operatorname{int}M$ in the proof of Theorem~\ref{thm:real}. This gives
a closed real algebraic submanifold $A\subset\R^N$ defined by rational
equations and diffeomorphic to $\operatorname{int} M$. Clear denominators
and form the graph and the unit fibre over $\Z$, with at least two
independent zero coordinates. The central graph on real points is a closed
smooth submanifold with free tangent bundle of rank $d$, since $\operatorname{int}
M$ is open in $\R^d$. Its real normal bundle becomes trivial upon adding $d$
trivial directions. Apply the complement and join proof of
Theorem~\ref{thm:mot} in ordinary topology, using the real tubular-neighbourhood
theorem in place of motivic purity. A real punctured $r$-space has the type
of $S^{r-1}$, so codimension $c$ gives $\Sigma^{c-1}A_+$. Appending zero
coordinates increases $c$ by one at every step. Over $\Z$ the unit
fibre is still a locally trivial affine-space bundle over its open image.
That image has complementary codimension at least two in every fibre
by the two independent coordinates; hence the smoothness, rationality and
factoriality arguments apply in every characteristic. In the total space,
localization gives a surjection from $\mathrm{CH}^i(\A^b_{\Z})=
\mathrm{CH}^i(\operatorname{Spec}\Z)$ onto $\mathrm{CH}^i$ of the open image,
and the former vanishes for $i>0$. Homotopy invariance for affine bundles
finishes the argument for $Y$ and its field fibres.
\end{proof}

\par\Needspace{8\baselineskip}
\begin{question}[A uniform motivic suspension]\label{q:suspension}
Over $\mathbb C$, is there a bound $c(d)$ such that for every
smooth connected projective $d$-fold $X$ and every $c\ge c(d)$
the pointed motivic space $S^{2c-1,c}\wedge X_+$ has a smooth
rational factorial affine cubic model as in Theorem~\ref{thm:mot}?
Already for curves, can the suspension be chosen independently
of the genus? The construction pays for the equations of a
presentation in suspension coordinates.
\end{question}

\section{Interpolation at the real place}

The real input used here is the regular integral hypersurface model for
a thickening of any finite complex (Lemma~\ref{lem:rational-ck} and Theorem~\ref{thm:real}).
In detail, thicken a finite simplicial model of $K$ to a compact
smooth regular neighbourhood $M$ in Euclidean space. Its interior
is homotopy equivalent to $K$. The integral-coefficient refinement
of Calcut--King gives $f_0\in\Z[x_1,\ldots,x_a]$ with $0$ a regular
real value and $f_0^{-1}(0)$ diffeomorphic to $\operatorname{int}M$.
Extra free coordinates preserve this homotopy type.

\begin{lemma}\label{lem:weight}
Let $f$ be a real polynomial with $0$ a regular value. For suitable
$k$ and $\epsilon>0$, every smooth function $\delta$ with
\[
 |\delta(x)|+\|\nabla\delta(x)\|
     \le\epsilon(1+\|x\|^2)^{-k}
\]
gives a regular zero set of $f+\delta$ isotopic to $f^{-1}(0)$.
\end{lemma}
\begin{proof}
The critical values of squared radius on the smooth semialgebraic
$f^{-1}(0)$ form a semialgebraic measure-zero set, hence a finite set.
Outside a large ball, the polynomial
$f^2+\|x\wedge\nabla f\|^2$ is strictly positive. Its minimum on the
sphere of radius $r$ is a positive semialgebraic function, so is bounded
below by a negative power of $r$ for all sufficiently large $r$.
Here $\|x\wedge\nabla f\|^2=\|x\|^2\|\nabla f\|^2-
(x\cdot\nabla f)^2$. Put $f_t=f+t\delta$. At zeros of $f_t$ outside
that ball, choose $k$ sufficiently large and $\epsilon$ small to get
\[
 |f|^2\le\tfrac12(f^2+\|x\wedge\nabla f\|^2),\qquad
 \|x\wedge\nabla\delta\|<\tfrac12\|x\wedge\nabla f\|.
\]
Thus the component of $\nabla f_t$ tangent to the sphere is nonzero.
On the compact part, ordinary regularity gives $\nabla f_t\ne0$ near
its zeros for all $0\le t\le1$. Near the moving zero set solve
$\nabla f_t\cdot V_t=-\delta$, using the tangential gradient outside
and the ordinary gradient inside. Patch these solutions and a local
cutoff near the zero set to obtain a smooth time-dependent ambient
vector field tangent to the outer spheres. Its flow exists throughout
$[0,1]$ because trajectories cannot escape to infinity. It carries
$f^{-1}(0)$ onto $f_1^{-1}(0)$. This is the weighted isotopy argument
in Calcut--King \cite[Lemma~3]{CK}.
\end{proof}

Place the $q_p$ and $f_0$ on a common affine space (disjoint coordinate
blocks for the different $q_p$ are permitted). By coefficientwise
Chinese remaindering choose $Q\in\Z[x]$ of degree at most three whose
reduction at each $p\in S$ is the specified polynomial with extra free
variables. If $S$ is empty let $Q=0$. Put $N=\prod_{p\in S}p$ with
empty product one. Adjoin a variable $z$ and let
\[
 T=1+N(\|x\|^2+z^2),\qquad F=CN f_0(x)T^L+Q(x)+Nz .
\]
Apply Lemma~\ref{lem:weight} to $f_0$ on the full space of $(x,z)$.
Take $L$ so large that $(Q+Nz)/T^L$ and its derivatives decay with
the required weight, and take $C$ a sufficiently large positive integer.
Division of $F$ by $CN T^L$ exhibits the permitted perturbation. Thus
$F^{-1}(0)(\R)$ is regular and has the homotopy type of $K$.
At each chosen prime $F\equiv Q$. Outside $S$, $F$ is nonconstant
in every characteristic since the coefficient of $z^1$ is precisely $N$.

\section{An obstruction at every other prime}

Introduce the variables $y,s$ and set
\[
 P(v)=(1+v^2)(1+v+v^2),\quad f=F\,P(NFy),\quad
 h=f^2+\sum_{i=1}^{v}(1+s^{2i})(\partial_i f)^2 .
\tag{1}\label{eq:smooth}
\]
Here $v$ in the summation denotes the number of coordinates of $(x,z,y)$,
and $\partial_i$ ranges over those coordinates. The function $P$ is positive
on $\R$. Each coefficient $1+s^{2i}$ is positive there as well, so
$f^{-1}(0)(\R)$ stays regular and $h>0$ on the real ambient space.
The polynomial $f$ reduces to $Q$ at every chosen prime, and
\[
                   G=f+N(ha-1)b
\tag{2}\label{eq:G}
\]
has real zero set homotopy equivalent to $\Sigma K$. Indeed over
$\R$ the coordinate change $a'=ha-1$ is globally smooth, and a
split pair takes the reduced suspension of a regular real zero set
(Lemma~\ref{lem:susp}). Over any field where $N$ is invertible the zero
set of $G$ is smooth. At $h=0$ its derivative in $b$ is $-N$.
On $D(h)$ use the coordinate $a'$; a singular zero would require
$f=0$ and all derivatives of $f$ to vanish, which implies $h=0$.

The choice of $P$ gives a uniform witness at every prime outside $S$.
Let $k=\overline{\F}_p$ with $p\notin S$. There are at least two distinct
simple roots $\alpha$ of $P$ in $k$. The two factors are relatively
prime in every characteristic; in characteristic two use the quadratic
$v^2+v+1$, and in characteristic three use $v^2+1$. For each such root
the equation $NFy=\alpha$ defines an irreducible component of $f=0$,
isomorphic to $D(F)$ times the free $s$-line. Along this component
$\partial_y f=NF^2P'(\alpha)$ is nonzero. Since the powers $s^{2i}$
are distinct, $h$ does not vanish identically there. Thus $B=D(h)$ is
a dense open in its ambient affine $n$-space, where $n$ counts
$(x,z,y,s)$, and $B\cap V(f)$ has at least two irreducible components
of dimension $n-1$.

At $h=0$ the coordinate $a$ is free and $b$ is prescribed. At $h\ne0$
one counts a split product equation. For every finite extension field of
cardinality $q$,
\[
          \#V(G)(\F_q)-q^{n+1}
              = q\,\#(B\cap V(f))(\F_q)-\#B(\F_q).
\tag{3}\label{eq:count}
\]
Write $\rho$ for the number of geometric components of dimension $n-1$
in $B\cap V(f)$. Along all extension degrees divisible by one fixed
integer the components are defined over the extension; Lang--Weil \cite{LW} gives
$(\rho-1)q^n+O(q^{n-1/2})$ for the difference in~\eqref{eq:count}.
Here $\rho\ge2$. Consequently $V(G)$ cannot be geometrically isomorphic
to affine space even after taking an affine-space product. Such an
isomorphism would descend to some finite extension and force zero
difference on all multiples of its degree.

\section{One cubic equation and the formal fibres}

Write $G=Q+NH$ with $H=(f-Q)/N+(ha-1)b$ integral. Evaluate $H$ by a
division-free circuit with $g$ multiplications. At a gate with affine
operands $L_i,M_i$ in the earlier coordinates introduce fresh variables
$A_i,B_i,Z_i$ and record the errors $A_i-L_i,B_i-M_i,A_iB_i-Z_i$.
Let $e_j$ be the full error list and $H_{\rm out}$ the affine output.
With fresh multipliers $w_j$ and $l\ge2$ free split pairs define $Y$ by
\[
              Q+N\left(H_{\rm out}+\sum_{j=1}^{3g}w_je_j+
                                      \sum_{i=1}^l u_iv_i\right)=0 .
\tag{4}\label{eq:cub}
\]
A redundant multiplication ensures total degree precisely three.
Every cubic term contributed by the circuit uses fresh variables.
For sparse input on disjoint variable blocks, $Q$ may be chosen as a
sum of fixed integer CRT multiples of their separate lifts, so its cubic
terms have the same disjointness property.

Using the errors as triangular coordinates gives
$H_{\rm out}=H+\sum e_jD_j$. Translating $w_j$ by $D_j$ makes
\eqref{eq:cub} polynomially equivalent over $\Z$ to $G$ plus $3g+l$
split pairs with coefficient $N$. Over $\R$ each is one more suspension,
so $m=1+3g+l$ runs through all sufficiently large integers. Over each
unmarked field the degree-one partial derivatives in the split
variables ensure smoothness away from their origin, and at the origin
smoothness follows from~\eqref{eq:G}. Such a fibre is geometrically
rational by solving for one variable. Its coordinate ring is factorial:
inverting the last $u_i$ gives a Laurent polynomial ring, and the
quotient by $u_i$ is integral, since at least one other split pair makes
the equation primitive and linear in one multiplier over the polynomial
ring in the remaining variables. Apply Nagata's criterion.
Over every unmarked finite field each new split pair multiplies the
difference from the affine-space count by $q$, by splitting according
to the value of the first coordinate. Hence the nonvanishing from
\eqref{eq:count} persists after every stabilization.

Over $p\mid N$, equation~\eqref{eq:cub} becomes exactly $q_p=0$
with the remaining variables free. Smoothness of the total morphism
over $\Z$ follows from the relative hypersurface Jacobian criterion
at every geometric point. Over $\Z[1/N]$ the same split-pair proof
gives a factorial domain; if $X_p$ is geometrically integral for all
$p\mid N$, each such $p$ is a prime element of the full ring. The
latter embeds in its characteristic-zero localization by flatness
and is a domain; Nagata yields factoriality over $\Z$.
Given designated points modulo all marked primes, lift their common
coordinates to integers by CRT, choose arbitrary other gate coordinates
and multipliers, and put the last $u_l=1$. The partial value of the
left side of \eqref{eq:cub} is divisible by $N$, so the last $v_l$
can be chosen integrally. At high suspension all the real loci here are
path-connected; the real marking can then use that integral point.

Finally an isomorphism of the reductions of two smooth affine
$\Z_p$-schemes lifts compatibly at each order. If their coordinate
rings are $A,C$ and $A\to C/p^j$ has been chosen, formal smoothness
lifts it to $A\to C/p^{j+1}$ \cite{Stacks}. The resulting map
$A/p^{j+1}\to C/p^{j+1}$ is an isomorphism because it is one on each
graded piece for the $p$-adic filtration: flatness identifies these
pieces with the corresponding reduction mod $p$. Applying this result to
the cylinder on $\mathcal X_p$ proves Theorem~\ref{thm:places}.
One can also use formally smooth lifts, lifting an affine presentation
or the corresponding adic algebra at each finite level.

\begin{corollary}\label{cor:exact}
For each finite set $S$ of primes and each nonempty finite based CW
complex $K$, there are smooth cubic hypersurfaces over $\Z$ with entire
real locus $\Sigma^m K$ for every sufficiently large $m$, such that
all geometric fibres are rational factorial and
\[
   \{p:Y_{\overline{\F}_p}\cong\A^D_{\overline{\F}_p}\}=S.
\]
At $p\in S$ the completions are formal affine spaces. At $p\notin S$
the point counts differ from those of affine space over all sufficiently
large extensions of sufficiently divisible degree, including after any
affine-space product. The total coordinate ring is factorial.
\end{corollary}
\begin{proof}
Choose a linear equation at every marked prime. The proof also works
with $S=\varnothing$, using $N=1$.
\end{proof}

\begin{corollary}\label{cor:mot}
For each $p\in S$ choose independently a smooth separated finite-type
$\F_p$-scheme $T_p$. For every tuple of sufficiently large $c_p$ and
every sufficiently large $m$ (the threshold for $m$ may depend on the
tuple), a single smooth integral cubic has real locus $\Sigma^mK$ and
pointed unstable motivic fibre
\[
          S^{2c_p-1,c_p}\wedge (T_p)_+\qquad(p\in S).
\]
Every geometric fibre is rational and factorial, and no product of an unmarked geometric fibre with an affine space is itself affine space.
\end{corollary}
\begin{proof}
Choose the pointed cubic from the unstable motivic suspension theorem
(Theorem~\ref{thm:mot})
for each $T_p$ and $c_p$. Its geometric fibres have the required
properties and it has an $\F_p$-point serving as its marking. Apply
Theorem~\ref{thm:places}; projection of the local cylinders is a
pointed motivic equivalence.
\end{proof}

\section{Strong approximation with prescribed reductions}

\begin{theorem}\label{thm:approx}
The generic fibre constructed in Theorem~\ref{thm:places} satisfies strong
approximation away from the real place: its rational points are dense in
its finite adelic points. If every marked fibre has an $\F_p$-point,
the integral points are dense in $\prod_p Y(\Z_p)$ and the reduction
$Y(\Z)\to Y(\Z/M)$ is onto for every $M\ge1$.
\end{theorem}
\begin{proof}
We prove a direct integral approximation statement for the two free split
pairs in~\eqref{eq:cub}. Write its equation as
\[
           A(x)+N\sum_{i=1}^l u_i v_i=0,\qquad l\ge2,\quad\deg A\le3.
\]
Take finitely many required $p$-adic neighbourhoods, with integral points
required at every other prime. Enlarge their prime set $T$ to contain the
primes of $N$, using integral neighbourhoods at the newly added ones.
After shrinking inside any prescribed neighbourhood, choose a point with $(u_1,\ldots,u_l)\ne0$.
Indeed the generic fibre is smooth and geometrically integral and its open
locus $u_1\ne0$ is nonempty. A proper closed subset of such a variety
has empty interior on its smooth $\Q_p$-points: use an \'etale coordinate
chart and the $p$-adic inverse function theorem, or the identity theorem
for analytic functions on a ball. This perturbation can preserve any
given congruence and integrality conditions.

Choose a positive integer $d$ supported on primes where denominators
are permitted so that at all primes in $T$ the target coordinates
\[
             z=dx,\qquad \xi_i=du_i,\qquad \eta_i=d^2v_i
\]
are integral. In these coordinates the equation is
\[
           B(z)+N\sum_i\xi_i\eta_i=0,
           \qquad B(z)=d^3 A(z/d)\in\Z[z].
\]
Choose an integer $L$ supported on $T$ and sufficiently divisible so that
approximation in these new coordinates modulo $L$ implies all requested
neighbourhoods in the original coordinates. Write
$e_p=\min_i v_p(\xi_{i,p})$ for the nonzero local vector and set
$g=\prod_{p\in T}p^{e_p}$. Choose integral approximations to all
coordinates to precision divisible by $NLg$, with $p$-exponents also
greater than $e_p$ at every $p\in T$. We may achieve
$\gcd(\xi_1,\dots,\xi_l)=g$: choose $\xi_1$ nonzero, and for every prime
outside $T$ dividing it, choose $\xi_2$ nonzero modulo that prime in
addition to its prescribed precision. This uses $l\ge2$ and the Chinese
remainder theorem. At $T$ the chosen precision fixes the minimum valuations.

The residual $B(z)+N\sum_i\xi_i\eta_i$ is divisible by $NLg$ since the
target local points solve the equation. B\'ezout now gives changes
$\eta_i\mapsto\eta_i+Lt_i$ with $t_i\in\Z$ which kill this residual.
Rescaling gives the required rational point; its coordinates are integral
where denominators were prohibited. Choosing $d=1$ proves density of
integral points in the adelic integral locus. A point modulo $M$ lifts at
primes of $M$ by smoothness; at the other marked primes lift any residue
point. At every unmarked prime the open split-pair chart gives an integral
point. This proves the surjectivity assertion.
\end{proof}

\begin{corollary}\label{cor:elliptic}
For each $p\in S$ choose any elliptic curve $E_p/\F_p$, with
$a_p=p+1-\#E_p(\F_p)$. Given $K$ and every sufficiently large $m$, the
smooth cubic in Theorem~\ref{thm:places} may have all geometric fibres
rational and factorial, real locus $\Sigma^mK$, surjective
$Y(\Z)\to Y(\Z/M)$ for every $M$, and local zeta functions
\[
 Z(Y_{\F_p},T)=
 \frac{1-a_pp^{e+1}T+p^{2e+3}T^2}{1-p^{e+3}T},
 \qquad e=D-3,\quad p\in S .
\]
\end{corollary}
\begin{proof}
Take the smooth cubic threefold $X_p=\{uv=f_p(x,y)\}$ for an affine
Weierstrass equation $f_p$ of $E_p$ with its identity omitted. The
smoothness of the curve gives smoothness of $X_p$ by the Jacobian
criterion. Its coordinate ring is geometrically factorial by Nagata,
inverting $u$ and using the geometric integrality of the omitted divisor
$u=0$; it is rational on the same open. Each $X_p$ has a rational
point by taking $u=1$. Over $\F_{p^j}$ write $q=p^j$ and
$\alpha^j+\beta^j=q+1-\#E_p(\F_q)$. One split pair gives
$\#X_p(\F_q)=q^3-q^2+q(\#E_p(\F_q)-1)=q^3-q(\alpha^j+\beta^j)$.
The affine-space factor multiplies this by $q^e$, giving the zeta
function because $\alpha+\beta=a_p$ and $\alpha\beta=p$.
Theorem~\ref{thm:approx} gives the simultaneous integral reductions.
\end{proof}

\paragraph{How the finite set enters.}
Prescribing just the set of affine fibres already occurs in a relative
curve: $x(1+Ny)=1$ is an affine line at the primes of $N$ and a
multiplicative group elsewhere. The higher-dimensional construction gives
the same freedom with the stable topology prescribed independently, and
permits full cubic fibres in place of affine space. A second elementary
instance of the change of fibres is
\[
             x(x-1)+(ta-1)b+tuv=0.
\]
At $t=0$ this is $\A^4$. At every nonzero value its fibre is a split
smooth affine quadric with $q^4+q^2$ points over $\F_q$; projecting
away from $b$ identifies each thickening $t^j=0$ with affine space over
the thickened base. The geometric series for $1/(1-ta)$ gives the inverse,
independently of the characteristic.

\section{The obstruction to infinitely many affine fibres}

Let $Y$ be any smooth separated scheme of finite type and pure relative
dimension $D$ over $\Z$. Suppose its geometric fibre is isomorphic to
$\A^D$ at infinitely many primes (even an affine-space product
isomorphism suffices). For each fixed prime $\ell$, the compactly
supported direct images $R^i f_!\F_\ell$ are constructible over
$\Z[1/\ell]$, with geometric fibres computing compactly supported
cohomology \cite{SGA}. On a common dense open their ranks are constant.
One of the infinitely many primes in the hypothesis lies in this open.
Comparison over $\C$ and Poincar\'e duality therefore give
$H^*(Y(\C);\F_\ell)=H^*(\mathrm{pt};\F_\ell)$ for every $\ell$.
Smooth complex finite-type varieties have finite CW type, so integral
reduced homology vanishes. The Smith inequality for complex conjugation
shows that if $Y(\R)$ is nonempty then it is mod-two acyclic. One may
apply the finite equivariant CW form by equivariant semialgebraic
triangulation, or use compactly supported Smith theory followed by
mod-two Poincar\'e duality on the two smooth manifolds. Thus nonzero
reduced mod-two homology at the real place forces the set of geometrically
affine reductions to be finite. Corollary~\ref{cor:exact} realizes
every finite set.

\par\Needspace{8\baselineskip}
\begin{question}[Infinitely many affine reductions]\label{q:affine}
Let $Y/\Z$ be a smooth affine cubic of relative dimension $D$
with geometrically rational factorial fibres. If
$Y_{\overline{\F}_p}\cong\A^D_{\overline{\F}_p}$ for infinitely many
primes, must $Y_{\overline{\Q}}$ become affine space after taking
a product with some affine space? A uniform degree bound for
the isomorphisms and inverses would give a characteristic-zero
isomorphism by finite-type parameterization. Can integral acyclicity
be strengthened without such a bound?
\end{question}

\end{document}